\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.12in,textheight=8.78in,headheight=15pt,headsep=19pt,footskip=29pt,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,booktabs,xcolor,fancyhdr}
\definecolor{ink}{RGB}{21,62,86}
\definecolor{tone}{RGB}{71,83,94}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,filecolor=ink,
pdftitle={Geometry of Reusable Representations},pdfauthor={Apollo Huang},
pdfsubject={Mathematics preprint. See the research process and verification statement for AI contributions.},bookmarksnumbered=true]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\T}{\mathbb T}
\newcommand{\eps}{\varepsilon}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\cov}{\operatorname{Cov}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\KL}{\operatorname{KL}}

\newcommand{\mR}{m_{\mathrm{real}}}
\newcommand{\mB}{m_{\mathrm{bit}}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\cH}{\mathcal H}
\newcommand{\cI}{\mathcal I}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\begin{document}
\thispagestyle{plain}

\begin{center}
{\LARGE\bfseries Geometry of Reusable Representations\par}
\vspace{.45em}
\begingroup
\renewcommand{\thefootnote}{\fnsymbol{footnote}}
{\large Apollo Huang\footnote{\href{mailto:apollo@gradprop.org}{apollo@gradprop.org}}\par}
\endgroup
\end{center}
\vspace{.15em}
\begin{abstract}
An encoder observes a vector before learning which linear question it must answer. The answer must be a polynomial of fixed degree $D\ge2$ in the stored coordinates. For two isotropic signed-atom models with Gaussian noise fraction $\eta$, the least real width is comparable to the least positive integer $n$ satisfying
$(1-\eta)\tau_{n^D}+\eta\tau_n\le\eps$,
where $\tau_j$ is the spectral tail of the answer covariance. The comparison holds uniformly for $0\le\eta\le1$ and mean squared tolerances $0\le\eps\le\eps_0<1$. At fixed $0<\eps<1$ a logarithmic correction appears at $\eta=\eps$. For uniform counts, binary messages attain the same order at fixed tolerance. In the clean count model in dimension $P$, a typical rotation of the questions preserves the covariance kernel but raises the width at fixed $0<\eps<1$ from order $P^{1/(2D)}$ to $P^{1/D}$. At tolerance $\exp[-\log^2(2P)]$, the ratio of binary to real width has order $\log^{1/D}(2P)$ in the count basis. A specified random rotation tending to the identity raises this ratio to order $\log^2(2P)$ with high probability. All bounds hold for a fixed number of angle parameters under both average and worst-question mean squared error.
\end{abstract}

\begin{quotation}
\small\noindent\textbf{Preprint.} Apollo Huang directed the research. AI systems generated most of the text and substantial parts of the proofs. The results await independent human verification. See \hyperref[sec:methods]{Research process and verification}.
\end{quotation}

\section{What must be stored before the question arrives?}\label{sec:intro}
Consider $s$ independent pairs of fair signs $(a_j,b_j)$. A question is an angle $t$ and the requested value is
\[
                    \prod_{j=1}^s(a_j\cos t+b_j\sin t).
\]
The encoder must commit to its message before it sees $t$. For a fixed positive mean squared tolerance below one, an affine readout needs order $\sqrt s$ real coordinates. A quadratic readout needs only order $s^{1/4}$. Now replace the random answer function by a centered Gaussian process with exactly the same covariance $\cos^s(t-u)$. The quadratic width returns to order $\sqrt s$.

What changes between the two experiments? In the first, a signed count determines the entire response. Each question draws most of its squared mass from a short interval of counts. The decoder can use products both to identify this interval and to approximate the answer within it. In the Gaussian experiment, many independent directions must be represented at once. The dimension of the linear span of all quadratic monomials greatly overstates how much Gaussian energy a quadratic image can capture.

We study a mixture of the two experiments. The Gaussian term is part of the requested answer. Even with the clean term known exactly, discarding the Gaussian term incurs a mean squared error equal to its variance fraction. This observation suggests a transition, but leaves open what happens at equality, whether both costs apply to a single decoder, and whether the separate components must be observed. We resolve these questions for the family below.

\subsection{Observation and readout}
Fix integers $g\ge1$ and $D\ge2$. Let $s$ tend to infinity through integers and put
\[
 \cH=\{0,\ldots,s\}^g,\qquad P=(s+1)^g,\qquad R=s^{g/2},\qquad M=2^{gs}.
\]
Use normalized Haar measure on $\T^g=(\R/2\pi\mathbb Z)^g$. For a question $\theta\in\T^g$, let $q_\theta$ be a unit vector in $\R^d$. With $I$ uniform on the $d$ coordinates, $\sigma$ a fair sign and $G$ standard Gaussian in $\R^d$, all independent, set
\begin{equation}\label{eq:model}
 Z=\sqrt d\,\sigma e_I,\qquad X=\sqrt{1-\eta}\, Z+\sqrt{\eta}\,G,\qquad
 Y_\theta=\ip{q_\theta}{X},\qquad 0\le\eta\le1.
\end{equation}
There are two choices of coordinates.
\begin{itemize}
\item In the \emph{count model}, $d=P$, $I$ is uniform on $\cH$, and
\begin{equation}\label{eq:count}
 q_\theta(h)=w_\theta(h)=
 \prod_{j=1}^g \binom{s}{h_j}^{1/2}
          \cos^{s-h_j}\theta_j\,\sin^{h_j}\theta_j .
\end{equation}
\item In the \emph{word model}, $d=M$, $I$ is a uniform binary word of length $gs$, and
\[
 q_\theta=v_\theta=\bigotimes_{j=1}^g(\cos\theta_j,\sin\theta_j)^{\otimes s}.
\]
\end{itemize}
Write $0^0=1$. Each block count of a uniform word has a binomial distribution. There are $B_h=\prod_j\binom{s}{h_j}$ words with counts $h$, each with entry $w_\theta(h)/\sqrt{B_h}$. Repeating and dividing by $\sqrt{B_h}$ defines an isometric embedding of the query vectors. The induced distributions of active counts are different. For $g=1$ and $\eta=0$ the opening product has the word answer law up to an angle change. A normalized two-point Hadamard transform sends a pair of signs to a uniform signed coordinate of length $\sqrt2$. Tensoring retains the word and the product of the signs. The original pairs also contain $s-1$ independent sign bits conditional on this statistic. Our upper bounds discard these bits and the lower bounds allow a randomized choice of message.

An encoder is a measurable function $z(X)$ with values in $\R^m$ or $\{0,1\}^m$. It observes only $X$. For each $\theta$ the prediction is $p_\theta(z(X))$, a real polynomial of total degree at most $D$ with measurable coefficient functions of $\theta$. Intercepts are free. Both maps may use all public parameters, including $\eta$ and the query family. The decoder has no other information about the input. We charge the width $m$, allowing arbitrary computation and access to all $m$ entries. For a binary message $m$ is the total number of bits.

For $e_\theta=Y_\theta-p_\theta(z(X))$ consider separately
\begin{equation}\label{eq:risks}
         \int_{\T^g}\E |e_\theta|^2\,d\theta
    \qquad\text{and}\qquad
         \sup_{\theta\in\T^g}\E |e_\theta|^2 .
\end{equation}
The question is independent of the input. The second risk controls every fixed question, with the supremum outside the expectation. Write $\mR$ and $\mB$ for the corresponding least widths at risk at most $\eps$. Each assertion holds for either criterion unless qualified. Lower bounds will use the first and upper bounds the second. In particular, all questions in an upper bound use one message.

\subsection{Results}
For both experiments and every $\eta$,
\begin{equation}\label{eq:kernel}
  \E Y_\theta Y_\phi=\ip{q_\theta}{q_\phi}
                   =\prod_{j=1}^g \cos^s(\theta_j-\phi_j).
\end{equation}
Order the $P$ numbers $2^{-gs}B_h$ as $\lambda_1\ge\cdots\ge\lambda_P>0$, padding with zeros. They are the eigenvalues of the kernel. Set $\tau_j=\sum_{i>j}\lambda_i$ and
\begin{equation}\label{eq:N}
 N=N(s,\eta,\eps)=\min\{n\in\mathbb N:n\ge1,\quad
                    (1-\eta)\tau_{n^D}+\eta\tau_n\le\eps\}.
\end{equation}
Constants in $\lesssim$ and $\asymp$ are independent of $s$ and of the moving parameters in the respective statements. Logs are natural except where a base is indicated.

\begin{theorem}[Real width]\label{th:real}
Fix $0<\eps_0<1$. For the count and word models, uniformly over $0\le\eta\le1$ and $0\le\eps\le\eps_0$,
\[
                         \mR\asymp_{g,D,\eps_0} N .
\]
The upper bound admits a globally Lipschitz encoder for each fixed choice of parameters. At zero error the exact real width is $P$ if $\eta>0$, and is of order $P^{1/D}$ if $\eta=0$.
\end{theorem}

Both sides of this comparison use the same tolerance. It allows a constant rescaling of the spectral indices. For example, replacing $n$ by $2n$ in a very small spectral tail can change the error by an unbounded factor.

\begin{theorem}[Noise transition and binary storage]\label{th:fixed}
Fix $0<\eps<1$. Put
\[
 a=(\eps-\eta)_+,\quad b=(\eta-\eps)_+,\quad
 L=1+\log\frac{1}{\max\{a,R^{-2}\}},\qquad F=(R L^{g/2})^{1/D}.
\]
Uniformly in $0\le\eta\le1$, the real width in both models and the binary width in the count model are of order
\begin{equation}\label{eq:fixed}
                              F+bR .
\end{equation}
The constants depend only on $g,D,\eps$. In the count model the binary upper bound uses $O_{g,D,\eps}(\log s)$ bits per coefficient for a given question. The message can be obtained by thresholding a uniformly Euclidean Lipschitz map into $[0,1]^m$. The resulting polynomial has a Lipschitz bound polynomial in $s$ on that cube.
\end{theorem}

For fixed noise fractions below, at and above $\eps$, the three orders are respectively
\[
              s^{g/(2D)},\qquad (s\log s)^{g/(2D)},\qquad s^{g/2}.
\]
At equality the clean approximation must improve with $s$. Buying a little Gaussian accuracy frees room for its residual. Above equality the excess term $bR$ dominates once $b$ is large compared with $[R(1+\log R)^{g/2}]^{1/D}/R$. Changing the floor $R^{-2}$ to any fixed negative power of $R$ preserves the order in \eqref{eq:fixed}.

\begin{figure}[tb]
\centering
\includegraphics[width=\linewidth]{spectral-index.pdf}
\caption{The integer index \eqref{eq:N} for $g=1$, $D=2$, $s=2^{20}$ and $\eps=0.1$, computed from binomial ratios. At $\eta=0,\eps,1$ it equals $42,54,1685$, respectively. The dot marks $\eta=\eps$. The enlarged panel shows the steps near equality. The theorem compares this index with width up to constants.}
\label{fig:index}
\end{figure}

The preceding law uses the relative position of the queries and the coordinate atoms. For an orthogonal $O$ on $\R^P$, keep the count observation fixed and replace $w_\theta$ by $O w_\theta$. Denote the two widths by $\mR(O)$ and $\mB(O)$. The matrix $O$ is known to both maps. All inner products in \eqref{eq:kernel} are unchanged.

\begin{theorem}[Typical orientation]\label{th:haar}
Fix $0<\eps<1$. For all sufficiently large $s$, with probability at least $1-\exp(-cPR)$ over a Haar orthogonal $O$, the following holds simultaneously for all $0\le\eta\le1$.
\begin{equation}\label{eq:haar}
             \mR(O)\asymp \mB(O)\asymp P^{1/D}+(\eta-\eps)_+R .
\end{equation}
The constants, including $c>0$, depend only on $g,D,\eps$. The upper estimates hold for every $O$. The lower estimates allow the encoder to observe the components separately and to use private randomness.
\end{theorem}

At zero noise, $D$-digit lookup is optimal up to constants for typical orientations, even when both maps adapt to $O$. For $D=2$ the cost rises from order $P^{1/4}$ to $P^{1/2}\asymp R$, the affine scale. For $D\ge3$ it remains $o(R)$. Rotating inputs and questions together would preserve all answers. For $g=1$, $D=2$, $P\ge2500$ and zero noise, Section~\ref{sec:finite} excludes all widths through $\sqrt P/25$ at tolerance $1/2$ with failure probability at most $\exp(-P^{3/2}/200)$.

\begin{theorem}[A higher precision comparison]\label{th:prec}
In the clean count experiment put $\ell=\log(2P)$ and $\eps=\exp(-\ell^2)$. Then
\begin{equation}\label{eq:high}
             \mR\asymp (R\ell^g)^{1/D},
             \qquad \mB\asymp(R\ell^{g+1})^{1/D}.
\end{equation}
Set $r=\lceil P^{1/D}/\ell^2\rceil$. Form $O$ by \eqref{eq:chart} with a fixed eigenbasis and a uniform draw from the specified Frobenius ball. Every draw has
\[
 \norm{O-I_P}_{\rm op}\le 2e^{-\ell^2/4},\qquad \rank(O-I_P)\le 2r .
\]
For all sufficiently large $s$, with probability at least $1-\exp(-c\ell Pr)$, simultaneously for both risks,
\begin{equation}\label{eq:tiny}
 \begin{aligned}
 (1-16/\ell)r &< \mR(O) \le r+C(R\ell^g)^{1/D},\\
 P^{1/D}/3 &< \mB(O) \le C P^{1/D}.
 \end{aligned}
\end{equation}
Both upper bounds hold for every draw. Here $c,C>0$ depend only on $g,D$.
\end{theorem}
Since $(R\ell^g)^{1/D}=o(r/\ell)$, the ratio $\mR(O)/r$ converges to one in probability. The binary-to-real width ratio has order $\ell^2$ with high probability. The rotation preserves all query inner products. Its allowed size tends to zero but exceeds the target root mean squared error $e^{-\ell^2/2}$. The identity satisfies the same rank and norm bounds and has the smaller costs in \eqref{eq:high}.

\subsection{Relation to prior work}
Polynomial manifold widths already have a linear-span obstruction. Buchfink, Glas and Haasdonk \cite[Lemma 1 and Theorems 6, 10]{BGH} bound the synthesis dimension by the number of parameter monomials. Bensalah, Nouy and Soffo \cite[Remark 2.2]{BNS} discuss the corresponding average Kolmogorov bound. The projection principle also underlies error estimates for operator reconstruction \cite{LMK}. Here the object being reconstructed is the whole answer function. Kon and Plaskota \cite{KP} study nonlinear approximation under partial information with a restriction on the number of dictionary terms. Plaskota \cite{P18} compares linear and nonlinear selection of terms for random orthogonal expansions with scaled i.i.d.\ coefficients. In our setting the readout is restricted by total degree, and the encoder may make arbitrary use of the observed sum.

Warren \cite{Warren} studied lower bounds for approximation by families depending polynomially on parameters. Maiorov and Ratsaby \cite{MR} treated Sobolev approximation by sets of finite pseudo-dimension. Xu, Chen and Lu \cite{XCL} study probabilistic and average widths in this setting. We need a bound on the Gaussian energy captured by directions of a shifted polynomial image. Coordinate pseudo-dimension alone cannot give such a bound linear in that dimension. The class of vectors with at most one nonzero coordinate, regarded as functions on $n$ indices, has pseudo-dimension one. On any two indices one can prescribe the outcomes opposite to those of zero at both thresholds, which requires two nonzero entries. Yet for independent standard Gaussians $G_i$, projection on the best coordinate captures $\max_{i\le n} G_i^2$ of expected order $\log n$.

Gao \cite[Proposition II.1, Theorem III.1 and Corollary IV.3]{Gao} exhibits different optimal measurement budgets for polynomial teachers on Gaussian inputs with matched tensor Gram data. That problem optimizes linear measurements followed by unrestricted prediction. Our targets are linear, the whole covariance kernel of the responses is fixed, and the restriction falls on the readout. We vary either the law of the observation or the orientation of the questions relative to a fixed law.

The power argument in Section~\ref{sec:lower} is related to the polynomial norming method of Altschuler and Parrilo \cite[Proposition 4.4 and Lemma 4.5]{AP}, who point to Bloom, Bos, Calvi and Levenberg \cite[Proposition 23 in the published version]{BBCL}. We use an optimal design \cite{KW} to pass from pointwise tails to a moment bound. Barvinok \cite[Corollary 1.4]{Bar} gives a related moment comparison on compact group orbits. See also Zhang and Kileel \cite{ZK} on polynomial images and Wang and Li \cite{WL} on normalized polynomial evaluations.

Parameter counts for typical hardness have precedents in matrix and tensor rigidity \cite{Malykhin}. Here the latent coordinates of every atom and the coefficients of all retained responses are joint polynomial parameters, so both maps can adapt to the rotation. After projection in Section~\ref{sec:tiny}, the real lower bound to leading order follows from a tube estimate of Zhang and Kileel \cite[Corollary 2.20]{ZKtube}. We use a direct sign count to specify the error term. Saab, Zhang and Zhang \cite[Theorem 3.1 and Proposition 4.5]{SZZ} compare volumes for unions of subspaces and polynomial images in layerwise quantization. Our comparison uses the same random target for both alphabets and constructs a real code attaining the leading constant.

Local Taylor approximation and trigonometric widths occur in reduced modeling \cite{ABMP,AGU}. Our construction needs a local factorization that uses only $D$ factors while encoding both the cell and its local powers. For bits, it combines private subcubes \cite{Ellis} with Walsh coefficient control \cite{Bshouty}. We give the details because an extra selection factor would alter the degree. The fixed-error regularity assertion concerns a pre-encoder before rounding. Stronger notions of stability control both continuous maps \cite{CDPW}. The cost of evaluating or learning them is outside the present model.

The location of the binary constraint matters. G\"unt\"urk and Li \cite{GL} quantize coefficients in Bernstein approximation. Kuroki et al.\ \cite{Kuroki} use binary matrix products to compress real matrices. Here a single binary message must support every question. All query-dependent coefficients may be real.

\section{Two spectral costs for one polynomial map}\label{sec:lower}
We first work in a finite-dimensional real Hilbert space. For a positive semidefinite operator $K$ write $\tau_j(K)$ for the sum of its eigenvalues past the largest $j$, counting multiplicities. Zero eigenvalues may be appended.

\begin{lemma}[Directions of a polynomial image]\label{lem:norm}
Let $p$ be a fixed vector polynomial of degree at most $D\ge1$ in $m\ge1$ variables. For fixed $y$, let $T$ be the closure of the vectors $(p(z)-y)/\norm{p(z)-y}$ with nonzero denominator. Let $H$ be a random vector such that for some $v>0$ every unit $t$ satisfies
\[
     \PP\{|\ip{H}{t}|>u\}\le 2\exp(-u^2/(2v)),\quad u>0 .
\]
For an absolute $C$ and every $x\ge0$,
\begin{equation}\label{eq:normtail}
 \PP\left\{\sup_{t\in T}|\ip{H}{t}|^2>Cv\big(m\log(2D)+x\big)\right\}
       \le e^{-x}.
\end{equation}
In particular the expectation of the squared supremum is at most $C'vm\log(2D)$. The empty supremum here is zero.
\end{lemma}
\begin{proof}
Suppose $T$ is nonempty. For each integer $q\ge1$ let $W_q$ be the span of $u_t=t^{\otimes q}$ for $t\in T$. Its dimension satisfies
\[
            d_q\le\binom{m+Dq}{m}\le[e(1+Dq/m)]^m .
\]
Indeed the vector coefficients of $(p(z)-y)^{\otimes q}$ span all its values. Rescaling by a nonzero scalar preserves inclusion in this span, which is closed. No regularity of the normalized map at its zeros is needed.

In orthonormal coordinates on $W_q$, maximize $\det M$ over the convex hull of $u_tu_t^\top$, $t\in T$. The hull is compact in finite dimension. Averaging over a basis chosen from the family gives a positive determinant. Hence the maximizer is invertible and has the form $M=\int u_tu_t^\top\,d\mu(t)$ for a finitely supported probability measure. As in the Kiefer--Wolfowitz equivalence theorem \cite{KW}, the right derivative of $\log\det((1-b)M+b u_tu_t^\top)$ at zero gives $u_t^\top M^{-1}u_t\le d_q$. For every $\xi\in W_q$, Cauchy--Schwarz yields
\[
 \sup_{t\in T}|\ip{\xi}{u_t}|^2
 \le d_q\,\xi^\top M\xi=d_q\int|\ip{\xi}{u_t}|^2\,d\mu(t).
\]
Take $\xi$ to be the projection of $H^{\otimes q}$ onto $W_q$. The measure is fixed independently of $H$. Tail integration gives $\E|\ip{H}{t}|^{2q}\le2q!(2v)^q$. Thus for $a>0$, by Markov's inequality,
\begin{equation}\label{eq:finitepower}
 \PP\{\sup_{t\in T}|\ip{H}{t}|^2\ge a\}
 \le \frac{d_q}{a^q}\int \E|\ip{H}{t}|^{2q}\,d\mu(t)
 \le 2d_q q!(2v/a)^q .
\end{equation}
Put $b=m\log(2D)+x$ and $q=\lceil b\rceil\le3b$. Then
\[
 \log d_q\le m(1+\log D)+m\log(1+q/m)\le3q ,
\]
since $1+\log D\le2\log(2D)$. Taking $a=2e^5 v q$ and $q!\le q^q$ makes the right side of \eqref{eq:finitepower} at most $2e^{-2q}\le e^{-x}$. This proves \eqref{eq:normtail} with $C=6e^5$. Integrate the probability bound for the expectation. In conditional applications one can take the supremum over rational $z$ with nonzero denominator by continuity on that open domain. No measurable selection of designs is needed.
\end{proof}

\begin{theorem}[Additive spectral lower bound]\label{th:mix}
Let $U$ be centered with finite covariance $K_U$ and let $H$ be an independent centered Gaussian with covariance $K_H$. Put
\[
        J=\binom{m+D}{D}-1,\qquad Q=\lceil C m\log(2D)\rceil
\]
for a sufficiently large absolute constant $C$. For every degree-at-most-$D$ polynomial $p$ on $\R^m$, $m\ge1$, and every random message $z$, even one chosen with both components available,
\begin{equation}\label{eq:mix}
 \E\norm{U+H-p(z)}^2\ge
 \max\{\tau_J(K_U+K_H),\ \tau_J(K_U)+\tau_Q(K_H)\}.
\end{equation}
\end{theorem}
\begin{proof}
Write $p=c+p_+$, separating the constant. Let $\Pi$ project onto the span of the nonconstant coefficient vectors, of dimension at most $J$. For any centered vector with covariance $K$, its expected squared distance to this affine space is
$\tr((I-\Pi)K)+\norm{(I-\Pi)c}^2\ge\tau_J(K)$.
This proves the first bound.

For the second bound, the pointwise loss dominates the squared distance to the polynomial image. This distance depends on $U+H$ alone, so a change of coupling that preserves its law is allowed. Split $H$ in law into independent Gaussians $H_0+H_1$, independent of $U$, with eigenvalues $\min(\mu_i,u)$ and $(\mu_i-u)_+$ in an eigenbasis of $K_H$, where $\mu_i$ are its decreasing eigenvalues. Condition on $U,H_1$ and write $y=U+H_1-c$. For any trial $z$, set $a=p_+(z)-\Pi y$. Its loss is
\[
 \norm{(I-\Pi)y}^2+2\ip{H_0}{(I-\Pi)y}+\norm{H_0}^2
                 -2\ip{H_0}{a}+\norm a^2 .
\]
The last two terms are bounded below by the negative of the squared supremum of Lemma~\ref{lem:norm} for the directions of $a$. The bound is uniform in $z$, so we may take the infimum before integrating. The cross term with $(I-\Pi)y$ has conditional mean zero. As $\norm{\cov(H_0)}_{\rm op}\le u$, the conditional lower bound is
\[
              \norm{(I-\Pi)y}^2+\sum_i\min(\mu_i,u)-Qu .
\]
For $u=0$ the same bound is immediate. Averaging the first term gives at least $\tau_J(K_U)$ by independence and centering. Take $u=\mu_{Q+1}$. The last two terms give exactly $\tau_Q(K_H)$, also at ties or when the rank is at most $Q$.
\end{proof}

The proof uses no common eigenbasis for $K_U$ and $K_H$. For a purely Gaussian vector, linear projection and \eqref{eq:mix} place the optimum between $\tau_Q(K_H)$ and $\tau_m(K_H)$. For later use, a weighted completion without spectral splitting gives, for $0<\alpha<1$,
\begin{equation}\label{eq:weighted}
\begin{split}
 \E\norm{U+H-p(z)}^2\ \ge\ &(1-\alpha)\E\norm{U-p(z)}^2+\tr K_H\\
 &-C\alpha^{-1}m\log(2D)\norm{K_H}_{\rm op}.
\end{split}
\end{equation}
Indeed condition on $U$ and bound $2\ip{H}{p(z)-U}$ by $\alpha\norm{p(z)-U}^2$ plus $\alpha^{-1}$ times the squared supremum of $|\ip{H}{t}|$ over the directions of $p(z)-U$ at fixed $U$. Independence gives the Gaussian tail bound after conditioning, even when the selected $z$ depends on $H$. This retains the distance to the actual selected output.

\section{The spectrum and the noise threshold}\label{sec:spectrum}
\subsection{Exact grids for the targets}
Expand each cosine power in \eqref{eq:kernel}. The frequencies are $\omega_h=2h-s\mathbf 1$, with weights $2^{-gs}B_h$. Distinct complex characters are orthogonal. The two frequencies $\pm\omega\ne0$ of common weight $\lambda$ give the two real coordinates
\[
       \sqrt{2\lambda}\cos(\omega\cdot\theta),\qquad
       \sqrt{2\lambda}\sin(\omega\cdot\theta).
\]
When $s$ is even there is also a single constant coordinate. These real vectors and the original queries have identical Gram kernels, hence are related by an isometry of their spans. In particular the query second moment has the asserted $P$ positive eigenvalues. Order ties in whole pairs. Any prefix can be completed by at most one direction, and the squared norm captured by a completed set is its spectral mass at every angle.

In each coordinate take $s+1$ points $\xi+\pi j/(s+1)$, $0\le j\le s$, with arbitrary offset. For the product grid let $A$ have rows $q_\theta^\top/\sqrt P$. Products of target entries have only frequencies $2k$ with $|k|\le s$ in each variable, so the root-of-unity sum gives
\[
                         A^\top A=\int q_\theta q_\theta^\top\,d\theta .
\]
Collect the $P$ predictions on this grid with the same normalization. They form one vector polynomial of the common message. For $U=\sqrt{1-\eta}\,AZ$ and $H=\sqrt\eta\,AG$, Theorem~\ref{th:mix} implies the lower bounds
\begin{equation}\label{eq:gridbound}
       \tau_J,\qquad (1-\eta)\tau_J+\eta\tau_Q
\end{equation}
on the grid risk. Averaging over offsets uniform on the full torus gives the same bounds for average risk by Tonelli. We only integrated products of the true questions by quadrature. The prediction loss itself need not be a trigonometric polynomial. For instance, $\sin^2(2(s+1)\theta)$ vanishes on the unshifted one-block grid and has mean $1/2$.

For fixed $D$, both indices $J,Q$ are bounded by $(C_Dm)^D,C_Dm$, respectively. Zero width gives risk at least one. Thus \eqref{eq:gridbound} proves the lower half of Theorem~\ref{th:real}. It applies without change to binary messages and every rotation. At degree one the first bound and completed projection already compare width with the usual spectral rank, to within one coordinate.

\subsection{Tail estimates}
There are positive constants depending only on $g$ such that
\begin{align}
 \lambda_1&\le C/R,\qquad \tau_j\le C e^{-c(j/R)^{2/g}} \quad(j\ge0),\label{eq:upper}\\
 R\lambda_{j+1},\ \tau_j&\ge c e^{-C(j/R)^{2/g}}
                                      \quad(0\le j\le c_0P).\label{eq:lower}
\end{align}
For the upper bound, retain a central cube of side $\lfloor j^{1/g}\rfloor$ in count-index space. Apply the binomial tail bound in each block, absorbing rounding and small $j$ into the constant. For $j\ge P$ the tail is zero. Stirling's bounds give the peak and, throughout $s/4\le h\le 3s/4$,
\[
 2^{-s}\binom{s}{h}\ge c s^{-1/2}\exp[-C(h-s/2)^2/s].
\]
The exponent follows from the bounded second derivative of binary relative entropy on this interval. A central cube of side at most $C_g(j+R)^{1/g}$ containing at least $j+\lceil R\rceil$ entries stays in the middle half for small enough $c_0$ and large $s$. After any $j$ deletions at least $\lceil R\rceil$ of these masses remain. This proves both lower estimates.

\subsection{The lower bound at moving noise fractions}
Fix $\eps$ as in Theorem~\ref{th:fixed}. The first bound in \eqref{eq:gridbound} and the peak estimate force $m\gtrsim R^{1/D}$. Since $1-\tau_Q\lesssim_D m/R$, the second gives
\begin{equation}\label{eq:slack}
      (1-\eta)\tau_J\le\eps-\eta+Cm/R,\qquad bR\lesssim m .
\end{equation}
Put $T=[R(1+\log R)^{g/2}]^{1/D}$ and $\Delta=T/R$. If $m\ge T$ we are done since $F\lesssim T$. Otherwise $b\lesssim\Delta=o(1)$, $1-\eta$ stays bounded away from zero and $J=O(T^D)=o(P)$. Equations \eqref{eq:lower} and \eqref{eq:slack} imply
\[
 c\exp[-C(m^D/R)^{2/g}]\le C'(a+\Delta).
\]
For small $a+\Delta$ take logarithms, and otherwise use the initial $R^{1/D}$ bound. This gives
\[
        m\gtrsim \big[R(1+\log(1/\max\{a,\Delta\}))^{g/2}\big]^{1/D}.
\]
Here $\log(1/\Delta)=(1-1/D)\log R-(g/(2D))\log(1+\log R)$ is comparable to $\log R$. We may replace $\Delta$ by $R^{-2}$ inside this estimate at constant cost. Together with $bR\lesssim m$ this proves the claimed lower bound, including noise fractions approaching the tolerance from either side.

\section{Encoding the clean component}\label{sec:local}
The count formula gives a way to spend roughly $m^D$ linear degrees of freedom using $m$ real features. The key is that each observation belongs to just one local cell, determined before the query. We will use the same approximation again for binary messages.

\begin{lemma}[Local count representation]\label{lem:cell}
Let $1\le k\le c_*s$ be an integer, with $c_*$ sufficiently small. There is an approximation $\widetilde w_\theta$ such that
\begin{equation}\label{eq:cell}
             \sup_\theta\norm{w_\theta-\widetilde w_\theta}^2
                            \le C_g e^{-c k}.
\end{equation}
Each count vector determines one label from a nominal alphabet of size $H_0\asymp_g(s/k)^{g/2}$ and at most $C_g k^g$ local values of modulus at most one. On that label the approximation is a linear combination of the values with coefficient absolute sum at most $C_ge^{C_g k}$. Only $O_g(1)$ labels are used at any question. For a signed atom in either model its approximate answer can be computed by a homogeneous degree-$D$ polynomial from
\begin{equation}\label{eq:cellwidth}
                            O_{g,D}((sk)^{g/(2D)})
\end{equation}
real coordinates. Its absolute value on every atom is at most $C_g\sqrt d$.
\end{lemma}

\begin{proof}
First take one block. Fold the query into $t\in[0,\pi/2]$ by taking absolute values of sine and cosine. The signs are recovered from the parity of $h$ and the known $s$. Put $\delta=\sqrt{k/s}$, and partition the quadrant into $\lceil\pi/(2\delta)\rceil$ equal cells, of length between $\delta/2$ and $\delta$. Assign $h$ to the cell containing $\alpha_h=\arcsin\sqrt{h/s}$, breaking ties consistently. Use a cell with center $c$ only when $|t-c|\le 3\delta$.

\emph{Omitted counts.} The squared true entries are probabilities of $\mathrm{Bin}(s,\sin^2 t)$. An omitted count has $|\alpha_h-t|\ge(5/2)\delta$. The distance between the square-root probability vectors $(\cos\alpha_h,\sin\alpha_h)$ and $(\cos t,\sin t)$ is at least $2|\alpha_h-t|/\pi$. Binary relative entropy dominates this squared distance by $-\log x\ge1-x$ applied to the square-root likelihood ratios. The Chernoff bound at the first excluded count on either side therefore bounds total omitted mass by $2e^{-c k}$. At either axis the binomial law is deterministic.

\emph{Edge cells.} If $c$ is within $9\delta$ of an axis, then either $h$ or $s-h$ is at most $100k$ throughout the cell, by $\sin u\le u$. Encode the exact local count by its indicator vector and use the true coefficients in a retained cell. This costs $O(k)$ local entries. In particular no logarithm at an axis will be used.

\emph{Interior cells.} Write $p=\sin^2c$, $q=\sin^2t$, $d(u)=\sin u\cos u$ locally, and set
\[
 V=3s\delta d(c),\qquad x=\frac{h-sp}{V},\qquad
 y=V\log\frac{\tan t}{\tan c}.
\]
On the intervals from $c$ to $\alpha_h$ and to any retained $t$, $d(u)$ is between fixed multiples of $d(c)$. Indeed, by concavity and the two zero endpoint values its relative change is at most $|u-c|/\dist(c,\{0,\pi/2\})$. Integrate the derivatives $2sd(u)$ and $1/d(u)$ of $s\sin^2 u$ and $\log\tan u$. It follows that $|x|\le1$ and $|y|\le Ck$. Direct calculation gives the one-block identity
\begin{equation}\label{eq:tilt}
 w_t(h)=w_c(h)\exp[-s\,\KL(p\Vert q)/2]\, e^{xy},
 \qquad
 \KL(p\Vert q)=p\log\frac pq+(1-p)\log\frac{1-p}{1-q}.
\end{equation}
Use $w_c(h)x^j$, $0\le j<J_0=\lceil C_0 k\rceil$, as the local entries. The associated coefficients are the middle factor in \eqref{eq:tilt} times $y^j/j!$. Their absolute sum is at most $e^{Ck}$. The relative error in replacing $e^{xy}$ by its Taylor sum is bounded by
\[
                   e^{2Ck}(eCk/J_0)^{J_0}\le e^{-c k}
\]
for large enough $C_0$. Summing squares with the true probabilities bounds the error on retained cells.

\emph{Combining blocks.} The label records the cell and parity in every block. Take products of the local lists and coefficients. There are boundedly many retained labels. A telescoping tensor difference proves \eqref{eq:cell}, since the approximating one-block norms are bounded. The word approximation repeats each entry divided by $\sqrt{B_h}$. This preserves the norm error. In either experiment the mean squared error on $\sqrt d\,\sigma e_I$ equals the squared vector error, and the absolute answer bound follows from the norm estimate.

\emph{Factoring the readout.} Pad each local list to length $J_1=O(k)$, using a common bound for edge and interior cells. Encode the joint label in $D$ digits of base $b_0=\lceil H_0^{1/D}\rceil$ and each of the $g$ local indices in $D$ digits of base $b_1=\lceil J_1^{1/D}\rceil$. A singleton alphabet uses just the zero digit. At position $l=0,\ldots,D-1$ store a coordinate for each possible label digit and tuple of local digits $d_j$. It is zero for a wrong label digit. Otherwise it is the product, over blocks, of these factors:
\begin{itemize}
\item for an interior block, $x_j^{d_j b_1^l}$,
\item for an edge block, the indicator that the $l$th digit of its local count index equals $d_j$.
\end{itemize}
At position zero also multiply by all interior carriers $w_{c_j}(h_j)$, by $\sqrt d\,\sigma$, and, in the word model, by $1/\sqrt{B_h}$. Multiplying the $D$ requested coordinates recovers the desired signed local entry on the specified label and zero on every other label. The decoder takes the corresponding linear combination. Its degree is $D$, and the width $D b_0 b_1^g$ satisfies \eqref{eq:cellwidth}.
\end{proof}

An exact fallback will be useful. Split the count label into $D$ digits of base $\lceil P^{1/D}\rceil$ and store one indicator vector per digit. Put the sign into the first vector, either as a multiplier for reals or by doubling its alphabet for bits. The product of the requested indicators selects a single table entry. This realizes any table of signed count answers in width $O_D(P^{1/D})$. It applies to words because the true word entry depends only on the counts. It also applies to arbitrarily rotated count questions.

\section{Real messages from the sum alone}\label{sec:real}
We finish the proof of Theorem~\ref{th:real}. We first record precisely how to replace access to the clean atom by a function of the observation. For $\eta<1$ let $A_s=\sqrt{(1-\eta)d}$. At every possible center $c=\pm A_s e_i$ use the gate
\begin{equation}\label{eq:gate}
     h_c(X)=\min\{1,\max\{0,2-6\norm{X-c}_\infty/A_s\}\},
     \qquad \widehat C=\sum_c h_c(X)c .
\end{equation}
The positive supports are disjoint. For a clean code $z_c$ assigned to the center, use $\sum_c h_c(X)z_c$ and take the requested linear measurements of $X-\widehat C$. These maps are Lipschitz for each size. If $C$ is the true center, then
\begin{equation}\label{eq:miss}
 \PP\{h_C(X)\ne1\}\le 2d\exp[-(1-\eta)d/(72\eta)]\qquad(\eta>0).
\end{equation}
Indeed it suffices that all coordinates of $\sqrt\eta G$ have modulus at most $A_s/6$. At zero noise the plateau is certain.

\begin{proof}[Proof of the upper bound in Theorem~\ref{th:real}]
Put $n=N$. Then $\tau_{n^D}\le\eps_0$, so $n^D\gtrsim R$ by \eqref{eq:upper}. If $n\ge c_3 P$, store the $P$ real coordinates of $X$ in the question span. In what follows $c_3>0$ is a sufficiently small constant chosen at the end.

First suppose $\eta\ge\eta_0=(1+\eps_0)/2$. Then $\tau_n\le\eps_0/\eta_0<1$, whence $n\gtrsim R$. For a sufficiently large fixed $B$, \eqref{eq:upper}--\eqref{eq:lower} yield
$\tau_{\lceil Bn\rceil}\le\eta_0\tau_n$ whenever $n<c_3P$, $c_3\le c_0$. Indeed the ratio is bounded by $C\exp[-(c B^{2/g}-C')(n/R)^{2/g}]$. Store a completed prefix through $\lceil Bn\rceil$ of the sum itself. Isotropy and pair completion give risk at most $\eta_0\tau_n\le\eps$ at every question.

Now let $\eta<\eta_0$. To approximate the clean answer to error at most $\tau_{n^D}/4$ before scaling by $\sqrt{1-\eta}$, suppose first $n^D\le c_2P$. Choose
\[
              k=\left\lceil C_2\{1+(n^D/R)^{2/g}\}\right\rceil .
\]
Take $C_2$ large enough using \eqref{eq:lower} and Lemma~\ref{lem:cell}, then $c_2\le c_0$ small enough to ensure $k\le c_*s$. The width is $O(R^{1/D}+n)=O(n)$. If $n^D>c_2P$ use the exact fallback. It also fits this width.

With the true center known, add a completed prefix through $n+1$ of the Gaussian residual. Its omitted part is centered and independent of the clean approximation error. The total ideal risk at every angle is at most
\begin{equation}\label{eq:ideal}
 (1-\eta)\tau_{n^D}/4+\eta\tau_{n+1}
                      \le\eps-\eta\lambda_{n+1}.
\end{equation}
Use \eqref{eq:gate} instead. On a miss, homogeneity multiplies the active clean prediction by the $D$th power of the gate, so it remains bounded by $C_g\sqrt d$. The change in the projected residual has norm at most $2\sqrt d$. On the plateau there is no change. By the triangle inequality in $L^2$ and \eqref{eq:miss}, for $0<\eta<\eta_0$ the change in RMS error is at most
\[
              C d e^{-c_4d/(2\eta)},\qquad c_4=(1-\eta_0)/72 .
\]
The change in squared risk is of the same order, as the ideal risk is at most one. This compares to the unconditional ideal predictor, so it requires no independence after selecting the plateau event.

For $n<c_3P$ equation \eqref{eq:lower} gives
$\eta\lambda_{n+1}\ge c\eta R^{-1}\exp(-C' c_3^{2/g}s)$.
Take $c_3\le c_0$ so small that $C'c_3^{2/g}<c_4/4$. Using $d\ge s$ shows that the ratio of the error change to this slack is at most
$C R(d/\eta)e^{-c_4d/(4\eta)}=o(1)$ uniformly, including arbitrarily small positive $\eta$. At $\eta=0$ no comparison is needed. This proves sufficiency.

Finally, when $\eps=0$ and $\eta>0$, on a grid of zero loss the answer vector has a density on a $P$-dimensional space. Such a grid exists by averaging offsets. A polynomial image of $\R^m$ with $m<P$ has zero $P$-dimensional volume there, by local Lipschitz continuity and a countable covering by bounded cubes. This excludes exact recovery. At zero noise \eqref{eq:gridbound} and exact lookup give the asserted order.
\end{proof}

A fixed orthogonal change of basis applied to both the count data and the queries can make every clean input coordinate bounded by $\sqrt2$. For example a normalized real discrete cosine matrix has entries at most $\sqrt{2/P}$ in modulus. The encoder can undo this isometry. Coordinatewise bounds of this kind allow large projections in other directions.

\section{A binary message at fixed error}\label{sec:bits}
Naively replacing every real coordinate by a number of bits proportional to $\log s$ would lose the claimed order. The count representation has a useful restriction. One label is active and the decoder must read several numbers at that label, returning zero at other labels. A common linear map can recover a quantized number at a specified address without paying its full precision at every address.

The logarithmic saving in the next lemma has a precedent in classical coin weighing \cite{ER,Lind,CM}. There the observations are integer sums of bits and one may use general inversion. Here the encoder chooses bits and a fixed real linear map must read out every coordinate simultaneously.

\subsection{Linear recovery at one address}
\begin{lemma}\label{lem:axis}
For $B,p\ge1$ integers, let $\mathcal A$ consist of $2^{-p}z e_i\in\R^B$ for all $i$ and integers $|z|\le2^p$. A binary word of length
\begin{equation}\label{eq:axis}
                       O\bigl(B(1+p/\log(2B))\bigr)
\end{equation}
suffices for exact recovery by a fixed linear map with absolute row sums at most four. Zero can be sent as the zero word. This order is necessary even under affine recovery.
\end{lemma}
\begin{proof}
We combine the private-vertex construction of Ellis \cite[Theorem 12]{Ellis} with control of Walsh coefficients as in coin weighing \cite[Section 2]{Bshouty}. Set $n=\max(8,\lceil\log_2(8B)\rceil)$, $N_0=2^n$ and $r=\lfloor n/4\rfloor$. In the Boolean cube select each vertex as a center independently with probability $1/V$, $V=\sum_{i=0}^r\binom ni$. A vertex has exactly one center within distance $r$, lying at distance exactly $r$, with probability
\[
                 \frac{\binom nr}{V}(1-1/V)^{V-1}\ge\frac{2}{3e}.
\]
The descending shell ratios are at most $1/3$. The expected number of qualifying vertices is at least $16B/(3e)>B$. Some realization therefore has at least $B+1$ such vertices, so we can select $B$ nonzero ones $a_i$. Let $F_i$ be the $r$ coordinates in which $a_i$ differs from its center. A different selected vertex cannot agree with $a_i$ outside $F_i$, since it would be strictly closer than $r$ to this center.

Write $\chi_a(x)=(-1)^{a\cdot x}$ and $Q=2^{r-1}$. To send $(l/Q)e_i$, $|l|\le Q$ integral, take a sign function $f$ on $F_i$ with $Q+l$ positive values among its $2Q$ arguments. Store the $N_0$ bits
\[
               z_x=(1+\chi_{a_i}(x) f(x|_{F_i}))/2.
\]
The $j$th reading is $(2/N_0)\sum_x\chi_{a_j}(x)z_x$. The constant term cancels because $a_j\ne0$. For $j\ne i$ a differing position outside $F_i$ cancels the rest in pairs. For $j=i$ the mean of $f$ is $l/Q$. Each row has absolute sum two.

Use $u=\lceil p/(r-1)\rceil$ groups for an expansion $\sum_{v=1}^u l_v Q^{-v}$. Use ordinary base-$Q$ digits with the common sign, allowing $l_1=\pm Q$ for the endpoints. Weight the group readings by $Q^{1-v}$, giving row sums at most four. Since $N_0=O(B)$ and $r-1\gtrsim\log(2B)$ this proves \eqref{eq:axis}.

For the converse, affine dimension forces at least $B$ bits. Sum one message from each address, choosing nonnegative levels independently. The $(2^p+1)^B$ different targets must have distinct summed words. With $m$ bits there are at most $(B+1)^m$ sums, even allowing a fixed offset in each recovery. This also illustrates the connection with additive spanning \cite{CH}.
\end{proof}

\subsection{Packing the local values}\label{sec:pack}
Fix $H_0$ possible labels, each with $T_0$ numbers in $[-1,1]$ rounded to the grid of Lemma~\ref{lem:axis}. With an integer $A\ge1$, put $B=\lceil H_0/A^{D-1}\rceil$. Inject the labels into $[B]\times[A]^{D-1}$, where $[A]=\{1,\ldots,A\}$. Send a separate word $z_v$ as in the lemma for each number at the first address. Send one indicator vector $u_l$ for each remaining digit $l=2,\ldots,D$. If $L_0$ is the linear recovery map, the polynomial
\begin{equation}\label{eq:substitution}
                 (L_0 z_v)_i \prod_{l=2}^D u_l(j_l)
\end{equation}
is the $v$th rounded number on label $(i,j_2,\ldots,j_D)$ and zero for an inactive label. In particular the linear reading consumes exactly one degree. The total width is
\begin{equation}\label{eq:balanced}
                O_D\big(A+T_0B(1+p/\log(2B))\big).
\end{equation}

For Lemma~\ref{lem:cell} use $T_0\asymp_g k^g$ including padding, with the sign absorbed into the local entries. Put $\sqrt{(1-\eta)P}$ into the coefficients. Before rounding these entries, the clean contribution has risk at most $C_ge^{-ck}$. Quantization changes the prediction on each valid atom by at most
\begin{equation}\label{eq:round}
                          C_g\sqrt P e^{C_g k} 2^{-p}.
\end{equation}
If $k=O(1+\log s)$, $p=C\lceil\log_2 s\rceil$ with sufficiently large fixed $C$ buys any prescribed inverse polynomial accuracy. Choose $A=\lceil(H_0T_0)^{1/D}\rceil$. Then $B\gtrsim H_0^{1/D}T_0^{-(D-1)/D}$, so $\log B\asymp\log s$. Since $BT_0\le A+T_0=O(A)$, \eqref{eq:balanced} is $O_{g,D}((sk)^{g/(2D)})$ with constants also depending on the precision choices.

\subsection{Reaching the transition}
We prove the upper bound of Theorem~\ref{th:fixed}. It will also be useful to prove the binary upper bound of Theorem~\ref{th:haar} for every rotation. Work first with $b\le b_0$, for a small fixed $b_0<(1-\eps)/2$ to be chosen. For the original counts, take $k=\lceil C L\rceil$ and choose the precision as above so that the mean squared clean error, including entry rounding, is at most
$\kappa(a+R^{-2})$ for a fixed $0<\kappa<1/8$. This costs $O(F)$ bits. In an arbitrary orientation we may instead use the exact signed table with $O(P^{1/D})$ bits and zero clean error.

First consider an encoder given the components. When $a\ge R^{-2}$ discard the Gaussian part. The total risk is at most $\eps-(1-2\kappa)a$. Otherwise $\eta\ge\eps/2$ eventually. Transmit one sign per selected real Fourier coordinate of the scaled Gaussian. Reconstruct a coordinate as $\sqrt{2\eta/\pi}$ times its sign. The residuals are independent and centered, and independent of the clean error. On a completed set of spectral mass $w$ the risk reduction at every angle is exactly $2\eta w/\pi$. By \eqref{eq:lower} at least $cR$ central directions have weight at least $c'/R$. Thus $O_{g,\eps}(1+bR)$ signs, completing a last pair if needed, buy reduction at least $b+3\kappa R^{-2}$. Choose the constant in this count first and then $b_0$ small enough for the directions to be available. The ideal risk is at most $\eps-\kappa R^{-2}$.

Apply \eqref{eq:gate} with the clean binary code of each center, and threshold the resulting entries at $1/2$. Use the corrected observation to compute the noise signs. Fix a common tie convention. Only one gate can be positive. A common threshold rule at equality therefore yields either one legal clean word or zero. Both actual and ideal predictions are bounded by a polynomial in $s$, since \eqref{eq:substitution} has bounded row sums and $k=O(\log s)$. As $1-\eta$ is bounded below, \eqref{eq:miss} makes the change in RMS, and hence in squared risk, $o(R^{-2})$.

\subsection{Large Gaussian fraction}\label{sec:large}
When $b>b_0$ the budget permits $O_\eps(R)$ bits. Choose a completed prefix of $n=O_{g,\eps}(R)$ modes with tail at most $\eps/4$. For a centered Gaussian of any variance at most one, a fixed symmetric clipped scalar quantizer $Q_0$ can have mean squared error at most $\eps/16$. Choose a large clipping radius and then a fine uniform mesh with zero included. Each output is an affine combination of a constant number of threshold bits. The ideal approximation of the Gaussian part, using only this quantized prefix, has risk at most $5\eps/16$ at every question by the centered independent residuals.

If $A_s^2=(1-\eta)P\ge C_0\log P$, send the exact clean label and quantize the corrected residual. The cost of the label is $O(P^{1/D})=O(R)$ since $D\ge2$. The clean predictions have magnitude at most $\sqrt P$ and the quantized Gaussian predictions at most $C_\eps\sqrt n$. Choose $C_0$ large enough in \eqref{eq:miss} to keep fixed slack.

If $A_s^2<C_0\log P$, quantize the selected coordinates of $X$ directly. Denote the clean shift in that orthogonal basis by $V$ and let
\[
            D_i'=Q_0(\sqrt\eta G_i+V_i)-Q_0(\sqrt\eta G_i).
\]
Conditioned on $V$ these variables are independent. Since $\eta\ge1/2$ eventually, the conditional probability of crossing any given threshold is at most $C|V_i|$ by the bounded Gaussian density. There are finitely many thresholds and output levels, so
\[
       |\E(D_i'\mid V)|+\E((D_i')^2\mid V)\le C_\eps |V_i|.
\]
For any restricted query $f$ of norm at most one, the expected conditional variance of $\sum f_iD_i'$ is $O_\eps(\sqrt{1-\eta})$. By Cauchy--Schwarz the expected square of its conditional mean is at most $C_\eps\E\sum_{i\le n}V_i^2=C_\eps n(1-\eta)$. Both vanish because $R\log P/P\to0$. The full clean target has RMS $\sqrt{1-\eta}$. Comparison to the Gaussian-only predictor by the triangle inequality therefore gives the required slack. This argument uses isotropy of the shift and avoids any assumption of independent signs in the Fourier basis.

\subsection{Regularity and precision}
Before thresholding the clean code, at most two gates contribute to a difference of outputs, so the vector Lipschitz constant is at most $12\max_c\norm{z_c}/A_s$ for stored clean codes $z_c$. For dense words near the transition, $\norm{z_c}\le\sqrt{m_{\rm clean}}$ and $A_s\gtrsim_\eps\sqrt P$. For exact digit lookup $\norm{z_c}=\sqrt D$ and gates are only used for $A_s^2\ge C_0\log P$ on the large-noise branch. The corrected observation has Lipschitz constant at most $13$. Implement each noise threshold by a clipped affine ramp into $[0,1]$ with midpoint at the threshold. Orthogonal measurement followed by a bounded number of ramps per coordinate has bounded vector Lipschitz constant. This proves the pre-encoder assertion. Hard thresholding itself can be discontinuous.

After substitution and collection, all coefficients and the number of monomials are bounded by powers of $s$, uniformly in the question. This follows from \eqref{eq:round}, the coefficient bound in Lemma~\ref{lem:cell} and the row sums in Lemma~\ref{lem:axis}. Exact label coefficients cost at most $\sqrt P$ in magnitude. Round the final coefficients to a dyadic mesh $s^{-C}$ or finer by at most a factor two. For large fixed $C$ the uniform output change is $o(R^{-2})$, within the reserved slack. This takes $O(\log s)$ bits per coefficient including its polynomial range. A degree-$D$ monomial on the message cube changes by at most $D$ times the largest coordinate change, yielding the polynomial Lipschitz bound. There is no precision guarantee for evaluating the public coefficient functions as functions of the question.

This proves the fixed-error upper bound for count messages. For real word messages repeat the transition construction with Lemma~\ref{lem:cell} directly. On a gate miss the clean prediction is $O_g(\sqrt M)$ and \eqref{eq:miss} is exponentially small in $M$. For $b>b_0$ use a completed prefix of $O_\eps(R)$ linear measurements of $X$ without any gates. This completes Theorem~\ref{th:fixed} and the upper estimate in Theorem~\ref{th:haar}.

\section{The cost of rotating the questions}\label{sec:haar}
We now prove the lower estimate of Theorem~\ref{th:haar}. One must allow both the encoder and the readout to depend on $O$. The following argument treats the entire list of latent coordinates and all the retained readout coefficients as variables of a single polynomial map.

\begin{lemma}[A weighted random frame]\label{lem:frame}
Let $v_1,\ldots,v_r$ be fixed orthonormal vectors in $\R^P$, $r\le P/2$, and $O$ Haar orthogonal. Write
\[
                 B=[\sqrt{\lambda_i}\,O v_i]_{i=1}^r\in\R^{P\times r}.
\]
For every matrix $A=[a_i]_{i=1}^r$ of unit Frobenius norm and $t\in\R$,
\[
         \E e^{t\ip{B}{A}_{\rm F}}\le
                 \exp\!\left(\frac{t^2\lambda_1}{2(P-r+1)}\right).
\]
\end{lemma}
\begin{proof}
A uniform point on the sphere in $n$ dimensions has first-coordinate even moments
\[
         \frac{1\cdot3\cdots(2j-1)}{n(n+2)\cdots(n+2j-2)} .
\]
This follows by writing a standard Gaussian as its independent radius and direction and comparing moments. Odd moments vanish. The power series thus bounds its moment generating function by $\exp(t^2/(2n))$. Condition on the preceding columns of the frame. The next column before scaling is uniform on the unit sphere in their orthogonal complement, of dimension $P-i+1$. Projecting $a_i$ can only reduce its norm. Iterating the conditional bound gives the result since $\sum_i\norm{a_i}^2=1$.
\end{proof}

\begin{proposition}[Simultaneous approximation of the atoms]\label{prop:rot}
Fix $0<\delta<1$. For some $c,c'>0$ depending only on $g,D,\delta$ and all sufficiently large $s$, with probability at least $1-e^{-c'PR}$ over $O$, the following holds for every shifted grid from Section~\ref{sec:spectrum}. Let $A_O$ have the rotated normalized queries as rows. For any vector polynomial $p$ of degree at most $D$ from $\R^m$ to $\R^P$ with $m\le cP^{1/D}$ and any list $z_1,\ldots,z_P$ in $\R^m$,
\begin{equation}\label{eq:list}
           \frac1P\sum_{j=1}^P\norm{\sqrt P A_Oe_j-p(z_j)}^2\ge1-\delta .
\end{equation}
\end{proposition}
\begin{proof}
Take $r=\lceil C_{g,\delta}R\rceil$ large enough that $\tau_r\le\delta/2$, using \eqref{eq:upper}. Then $r\le P/2$ eventually. Choose the same eigenbasis $v_i$ of the unrotated query second moment for every shift. Write $A_O=A O^\top$ for the unrotated grid operator $A$. Project onto the orthonormal grid directions $u_i=A v_i/\sqrt{\lambda_i}$, $1\le i\le r$. The target matrix with one row per atom is exactly $B$ of Lemma~\ref{lem:frame}, since
\begin{equation}\label{eq:frameid}
  \frac{\ip{u_i}{\sqrt P A_O e_j}}{\sqrt P}
  = \frac{v_i^\top A^\top A O^\top e_j}{\sqrt{\lambda_i}}
  =\sqrt{\lambda_i}(Ov_i)_j .
\end{equation}

Allow arbitrary projected coefficients and set $m=\lfloor cP^{1/D}\rfloor$, padding any smaller message. The projected predictions, with the same scaling, belong to the image of
\[
 (Z,C)\longmapsto
      \left(\sum_{|\beta|\le D} C_{\beta i} Z_j^\beta\right)_{j\le P,\,i\le r},
 \qquad Z\in\R^{P\times m}.
\]
This is a fixed map of degree at most $D+1$ in
\[
                         h=Pm+r\binom{m+D}{D}
\]
real variables. The variables can take different values for every $O$ and every shift. The set of possible prediction matrices is the same.

For each nonzero matrix $T$ in the image, projecting onto its line gives
\[
 \norm{B-T}_{\rm F}^2\ge\norm{B}_{\rm F}^2
             -|\ip{B}{T/\norm{T}_{\rm F}}_{\rm F}|^2 .
\]
We bound the supremum of this squared correlation. The zero prediction already has loss $\norm{B}_{\rm F}^2$. Apply Lemma~\ref{lem:norm} with $y=0$, $h$ variables and degree $D+1$. By Lemma~\ref{lem:frame} and exponential Markov, the variance proxy is at most $C_g/(PR)$. With probability at least $1-e^{-x}$ the supremum is at most
\[
                       C_{g,D}\frac{h+x}{PR}.
\]
Now $h/(PR)\le m/R+C_{g,D,\delta}(m+1)^D/P$. Since $P^{1/D}\lesssim_g R$, first choose $c$ small and then $x=c'PR$ with $c'>0$ small so that this last supremum is at most $\delta/2$ for all sufficiently large $s$. But $\norm B_{\rm F}^2=1-\tau_r\ge1-\delta/2$. Projection contracts the loss. This proves \eqref{eq:list}. The offset changes the projecting vectors $u_i$ but disappears in \eqref{eq:frameid}. The event concerns only $B$ and the fixed polynomial image. The supremum over a fixed compact set of directions is continuous in $B$, so this event is measurable. It covers all smaller widths by padding, with no union over offsets or codes.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:haar}]
On the event of Proposition~\ref{prop:rot}, freeze $G$, the input sign $\sigma$ and any independent random seed. The index $I$ remains uniform. For $\eta<1$ apply \eqref{eq:list} to the resulting list of encoded atoms, multiplying the polynomial by $\sigma/\sqrt{1-\eta}$. The mean square distance of the prediction to the clean target $U=\sqrt{1-\eta}\, A_O Z$ is at least $(1-\eta)(1-\delta)$. This holds also at $\eta=1$ trivially. It holds for arbitrary dependence of the assigned messages on $G$.

Restore the noise. Applying \eqref{eq:weighted} to the actual message, with $\tr K_H=\eta$ and $\norm{K_H}_{\rm op}\le C_g\eta/R$, bounds the grid risk below by
\begin{equation}\label{eq:rotloss}
        (1-\alpha)(1-\eta)(1-\delta)+\eta-C_{g,D}\alpha^{-1}\eta m/R .
\end{equation}
Choose $\alpha,\delta>0$ so that $(1-\alpha)(1-\delta)>\eps$, and decrease $c$ until $1-C_{g,D}\alpha^{-1}cP^{1/D}/R>\eps$ with fixed slack. Expression \eqref{eq:rotloss} is affine in $\eta$ and exceeds $\eps$ at both endpoints, so it exceeds $\eps$ throughout. Average over shifts. It follows that $m\gtrsim P^{1/D}$, even for real messages. The separate bound $m\gtrsim bR$ from \eqref{eq:slack} still applies. The two lower bounds and Section~\ref{sec:bits} prove the theorem.
\end{proof}

For the original orientation, one signed count and its position within a cell suffice for an efficient polynomial factorization. A typical rotation destroys this particular economy. The list argument rules out all competing polynomial factorizations of the same small width, even ones that use no cell structure.

\subsection{An explicit clean quadratic bound}\label{sec:finite}
\noindent\textbf{Finite form of Proposition~\ref{prop:rot}.}
Suppose $g=1$, $D=2$ and $P=s+1\ge2500$. With probability at least $1-\exp(-P^{3/2}/200)$ over $O$, the list loss in \eqref{eq:list} exceeds $1/2$ for all $m\le\sqrt P/25$, all offsets and all polynomial fits, including their intercepts. The same lower bound holds for the clean signed count experiment under either risk criterion.

\begin{proof}
Put $N_*=P^{3/2}$ and retain $r=\lceil4\sqrt P\rceil$ modes. Then $r\le P/2$. Choose the $r$ most probable counts to start at $\lfloor(P-r)/2\rfloor$ and run consecutively. The closest omitted count is at least $r/2$ from $s/2$, even if a pair of equal masses is split. Here only a lower bound on integrated grid energy is needed. Chebyshev's inequality gives $\tau_r\le s/r^2\le1/16$. Also $\lambda_1\le1/\sqrt P$. Indeed the peaks $b_j$ of the fair binomial laws of lengths $j$ obey
\[
        b_0=1,\qquad b_{2a-1}=b_{2a}=\frac{2a-1}{2a}b_{2a-2}.
\]
Induction gives $b_{2a}\le1/\sqrt{2a+1}$ since $(2a-1)(2a+1)\le(2a)^2$. The odd case follows too. Consequently $v=\lambda_1/(P-r+1)\le1/(0.92N_*)$.

Use the projection in Proposition~\ref{prop:rot} with this $r$. Pad to $m=\lfloor\sqrt P/25\rfloor\ge2$. Since $\binom{m+2}{2}\le1.5m^2$ for $m\ge2$ and $r\le4.02\sqrt P$, the joint cubic map has
\[
 \frac{N_*}{50}\le h=Pm+r\binom{m+2}{2}
 \le N_*\left(\frac1{25}+\frac{4.02\cdot1.5}{25^2}\right)<\frac{N_*}{20}
\]
variables. The lower estimate uses $\lfloor z\rfloor\ge z/2$ for $z\ge1$.

Take $q=4h$ and $a=7/16$ in \eqref{eq:finitepower}. The tensor span dimension there is at most $\binom{h+3q}{h}\le(13e)^h$. Integrating $\log x$ gives $q!\le e q(q/e)^q$. Since $8h/(0.92N_*a)<1$, the probability that the supremum of squared correlations is at least $a$ is at most
\[
 8eh(13e)^h\left(\frac{8h}{0.92N_* a e}\right)^{4h}
 \le 8eh(13/e^3)^h\le e^{-h/4}\le e^{-N_*/200}.
\]
Indeed $h\ge2500$, $\log(8eh)<0.1h$ and $\log 13<2.6$. Outside this event the loss is bounded below by the retained energy, at least $15/16$, minus a common quantity strictly below $7/16$. This proves the strict inequality simultaneously for all offsets. Use the positive list with $p$ and the negative list with $-p$ on the same event, allowing different messages. Averaging over signs and offsets proves the signed claim. The calculation also holds conditional on an independent encoder seed.
\end{proof}

\paragraph{What the finite bound measures.}
This sufficient constant is conservative. At $P=4096$ it excludes the two positive integer widths $m=1,2$ at clean tolerance $1/2$. A numerical fit to the positive list measures an achievable average loss on that list. It cannot give the lower bound or certify a code for the signed experiment.

\section{When a bit costs more than a real coordinate}\label{sec:high}
Throughout this section the source is the clean signed uniform count, $\ell=\log(2P)$, $k=\ell^2$, and $\eps=e^{-k}$. Theorem~\ref{th:real} and \eqref{eq:upper}--\eqref{eq:lower} give $\mR^D\asymp R k^{g/2}=R\ell^g$. Indeed this index is $o(P)$, so the lower tail bound can be inverted throughout the relevant range. We show that binary messages pay an additional factor of $\ell$ in the $D$th power of width.

\subsection{More precision at the active address}
Use Lemma~\ref{lem:cell} with its integer parameter equal to $\lceil Ck\rceil$ and round each local number to $p=\lceil C'k\rceil$ fractional bits. Choose $C$ first to make the clean RMS at most $\sqrt\eps/2$, then $C'$ large enough for the same bound on \eqref{eq:round}. We have $H_0\asymp R k^{-g/2}$ labels and $T_0\asymp k^g$ entries per label. In \eqref{eq:balanced} choose
\[
        A=\left\lceil (H_0T_0\ell)^{1/D}\right\rceil,\qquad
        B=\left\lceil H_0/A^{D-1}\right\rceil .
\]
Since $k=\ell^2$, $B$ is $R^{1/D}$ times a power of $\ell$ up to constants. Thus $\log B\asymp\ell$, and $1+p/\log(2B)=O(\ell)$. Now $T_0B\ell\le A+T_0\ell=O(A)$, proving the binary upper estimate in \eqref{eq:high}.

\subsection{Separation of integer combinations}
For $a\in\R^{\cH}$ write $Wa(\theta)=\sum_h a_h w_\theta(h)$ and $E(a)=\norm{Wa}_{L^2(\T^g)}$. The next estimate uses the actual coordinates of the questions. A product-of-arcs bound for Littlewood coefficients appears in \cite[Lemma 22]{KMMP}. See also \cite[Sections 4--5]{DOS} for related exponents in population recovery. Here the coefficients after choosing a binomial mode need not be integers, and the target norm uses real angles.

\begin{lemma}\label{lem:arc}
For $1\le d_0\le s$ an integer, let $\cI=\{0,d_0,\ldots,\lfloor s/d_0\rfloor d_0\}^g$. For any nonzero integer vector $a$ supported on $\cI$ with $\norm a_\infty\le P$ and any integer $L_0\ge1$,
\begin{equation}\label{eq:arc}
         E(a)\ge P^{-4 L_0^g-2}
                   \exp\!\left(-\frac{g\pi^2s}{2d_0^2 L_0^2}\right).
\end{equation}
\end{lemma}
\begin{proof}
Let $h^*$ be the lexicographically first nonzero index and choose $t_j=\arcsin\sqrt{h^*_j/s}$. The binomial probability at $h^*_j$ is maximal for this parameter, including the deterministic endpoints. Therefore $|a_{h^*} w_t(h^*)|\ge P^{-1/2}$. Define
\[
                     f(z)=\sum_{h\in\cI}a_h w_t(h) z^{h/d_0}.
\]
On the unit torus $|f|\le\norm a\le P^{3/2}$. Its logarithmic mean there is at least $\log|a_{h^*}w_t(h^*)|$. Indeed, divide out the smallest power of the first variable, use the submean inequality at zero in that variable and repeat on the surviving coefficient in each remaining variable. One may apply this argument to $\tfrac12\log(|f|^2+\rho)$ and decrease $\rho$ to zero, since the removed monomials have modulus one on the boundary. The box $[-\pi/L_0,\pi/L_0]^g$ has normalized measure $L_0^{-g}$. Using the upper bound outside the box shows that some $u$ inside it satisfies
\begin{equation}\label{eq:short}
                         |f(e^{iu})|\ge P^{-2L_0^g+3/2}.
\end{equation}

To return to real questions, view the count vector as a symmetric tensor in each block using the normalized equal-count basis. Change the two underlying orthonormal coordinates to $(1,\pm i)/\sqrt2$ and take the induced unitary bases on the symmetric powers. A real input $(\cos t_j,\sin t_j)$ has circular coordinates $e^{\pm i t_j}/\sqrt2$ up to order. The product entries have distinct character frequencies and squared moduli $\lambda_\nu$. Use the Hermitian inner product, conjugate-linear in the first slot. Since $a$ is real, pairing it with either a real or a complex input still gives the polynomial evaluation. Transform both arguments by the same unitary matrix. For the transformed coefficients $a'_\nu$, orthogonality gives
\[
               E(a)^2=\sum_\nu\lambda_\nu|a'_\nu|^2,\qquad
               \sum_\nu|a'_\nu|^2=\norm a^2 .
\]
In \eqref{eq:short} the vector for block $j$ becomes $(\cos t_j,e^{iu_j/d_0}\sin t_j)$. Its two circular squared moduli are $(1\pm b_j)/2$, where $b_j=\sin(2t_j)\sin(u_j/d_0)$ up to sign. If $q_\nu$ are the resulting product-binomial masses, the binomial theorem gives
\[
              \sum_\nu q_\nu^2/\lambda_\nu=\prod_j(1+b_j^2)^s
                  \le\exp(g\pi^2s/(d_0^2 L_0^2)).
\]
Apply H\"older's inequality with exponents $4,4,2$ to the factors
$(\lambda_\nu|a'_\nu|^2)^{1/4}$, $|a'_\nu|^{1/2}$ and $q_\nu^{1/2}\lambda_\nu^{-1/4}$. By Cauchy--Schwarz,
\[
 |f(e^{iu})|\le\sum_\nu |a'_\nu|\sqrt{q_\nu}
 \le E(a)^{1/2}\norm a^{1/2} P^{1/4}
                          \left(\sum_\nu q_\nu^2/\lambda_\nu\right)^{1/4}.
\]
Here $\sum_\nu q_\nu/\sqrt{\lambda_\nu}\le\sqrt{P\sum_\nu q_\nu^2/\lambda_\nu}$. Substituting \eqref{eq:short} and $\norm a\le P^{3/2}$ gives the exponential in \eqref{eq:arc} times $P^{-4L_0^g+1}$ as a lower bound. This implies the stated estimate.
\end{proof}

\subsection{Counting the monomials of a binary word}
Choose $L_0=\lfloor(c\ell)^{1/g}\rfloor$ and $d_0=\lceil C\sqrt{s/k}/L_0\rceil$. For instance, take $c=1/64$ and $C=2\pi\sqrt g$. For large $s$,
\[
          (4L_0^g+2)\log P+\frac{g\pi^2s}{2d_0^2 L_0^2}\le k/4,
       \qquad |\cI|\asymp_g R\ell^{g+1}.
\]
The size follows from $d_0\asymp\sqrt s/\ell^{1+1/g}$. Every nonzero combination in Lemma~\ref{lem:arc} therefore has norm at least $e^{-k/4}$.

For a code of average risk at most $\eps$, divide the prediction on the positive atom $\sqrt P e_h$ by $\sqrt P$ and call the resulting function $f_h$. Then
$\sum_h\norm{w_\cdot(h)-f_h}_{L^2}^2\le2\eps$.
Represent the binary message at each such atom by its list of square-free monomials, including the constant. The length is $J_b=\sum_{i=0}^{\min(m,D)}\binom mi$. If two sums of these lists on $\cI$, with integer multiplicities from $0$ to $P$, coincide, their difference $a$ satisfies $\sum_h a_h f_h=0$ at every question. Thus
\[
                    E(a)\le\norm a\sqrt{2\eps}\le P^{3/2}\sqrt{2\eps}<e^{-k/4}.
\]
Separation forces $a=0$. There are at least $(P+1)^{|\cI|}$ distinct sums, and each coordinate is an integer in $[0,P^2]$. Hence
\[
                  (P+1)^{|\cI|}\le(P^2+1)^{J_b},
            \qquad C_D(1+m)^D\ge J_b\ge|\cI|/2 .
\]
This proves the remaining estimate in \eqref{eq:high}. The argument allows coefficients of unrestricted real precision. The integrality is in the evaluated monomials.

\subsection{One small rotation for both message alphabets}\label{sec:tiny}
We prove \eqref{eq:tiny}. Fix $V=[v_1,\ldots,v_P]$, an orthonormal eigenbasis of the unrotated question second moment ordered by decreasing eigenvalue. Resolve all ties before drawing the rotation. Set
\[
       r=\lceil P^{1/D}/k\rceil,\quad n=P-r,\quad L=nr,\quad
       \rho=e^{-k/4},\qquad k=\ell^2 .
\]
Here $r=o(R)$, $n\ge P/2$ eventually, and $\lambda_i\ge c_g/R$ for $i\le r$ by \eqref{eq:lower}. Take $A$ uniformly in the Frobenius ball of radius $\rho$ in $\R^{n\times r}$ and put
\begin{equation}\label{eq:chart}
 O_A=V\begin{pmatrix}
                  (I-A^\top A)^{1/2}&-A^\top\\
                  A&(I-AA^\top)^{1/2}
                \end{pmatrix}V^\top .
\end{equation}
Each nonzero singular value $a$ of $A$ gives a planar rotation with sine $a$ and cosine $\sqrt{1-a^2}$. Thus $O_A$ is orthogonal, $\rank(O_A-I_P)\le2r$ and $\norm{O_A-I_P}_{\rm op}\le2\rho$. Write $V_1,V_2$ for the first $r$ and last $n$ columns of $V$. The identity
\[
                            V_2^\top O_A V_1=A
\]
will let us test both sorts of message against one random target. Its sign comes from the lower left block of \eqref{eq:chart}. We are rotating questions while keeping the input atoms fixed.

\paragraph{Why one block of extra coordinates suffices.}
A direct correction for $(O_A-I_P)w_\theta$ could use $2r$ coordinates. Its bottom component belongs to $V_2\operatorname{range}(A)$, since $(I-AA^\top)^{1/2}-I$ vanishes on $\ker A^\top$. Store the coordinates of $X$ on this space, at a cost of at most $r$ real entries. A linear readout supplies the bottom correction exactly. We recover the top component from the same code used to answer the original questions.

Use Lemma~\ref{lem:cell} at local order $\lceil Ck\rceil$, which is $o(s)$, with $C$ large enough to give root mean squared error at most $\sqrt\eps/2$ uniformly in the unrotated question. This costs $O_{g,D}((R\ell^g)^{1/D})=o(r/\ell)$ entries. Write $f_\phi$ for the prediction. On one fixed product grid from Section~\ref{sec:spectrum}, let $Q$ have rows $w_\phi^\top/\sqrt P$ and put $\widehat y=(f_\phi/\sqrt P)_\phi$. Then $\E\norm{\widehat y-QX}^2\le\eps/4$. For $b_\theta=V_1^\top(O_A-I_P)w_\theta$ and $\Lambda_1=\diag(\lambda_1,\ldots,\lambda_r)$ put
\[
 a_\theta= Q V_1\Lambda_1^{-1}b_\theta,\qquad
 Q^\top a_\theta=V_1b_\theta,\qquad
 \norm{a_\theta}^2=b_\theta^\top\Lambda_1^{-1}b_\theta\le 4\rho^2/\lambda_r .
\]
Here we used the exact identity for $Q^\top Q$ and $\norm{b_\theta}\le2\rho$. Thus $\ip{a_\theta}{\widehat y}$ recovers the top correction with root mean squared error at most $\norm{a_\theta}\sqrt\eps/2$. This is a linear combination of predictions of degree at most $D$ on one word. It costs no additional entries or degree. Adding the two corrections to $f_\theta$ has root mean squared error at most
\[
                (1+2\rho/\sqrt{\lambda_r})\sqrt\eps/2\le\sqrt\eps
\]
eventually, by the triangle inequality and $\rho\sqrt R=o(1)$. No independence of errors is needed. For bits, exact signed lookup always costs $O_D(P^{1/D})$.

\paragraph{A necessary matrix approximation.}
Fix a list of messages for the positive atoms. Let $\Phi(Z)$ be the $P$ by $\binom{m+D}{D}$ matrix of their evaluated monomials, including the constant. For binary messages use just the $J_b$ square-free monomials. Denote its column span by $S$. At every question the predictions on the positive list, divided by $\sqrt P$, form a vector in $S$. Hence success in average risk requires
\begin{equation}\label{eq:spaces}
  2\eps\ \ge\ \int\norm{(I-\Pi_S)O_Aw_\theta}^2\,d\theta
       =\sum_{i=1}^P\lambda_i\norm{(I-\Pi_S)O_Av_i}^2 .
\end{equation}
For the inequality, each atom has mass $1/(2P)$ and the squared rescaling contributes $P$. Keep the first $r$ terms. Since $\lambda_r\ge c_g/R$,
\[
 \norm{(I-\Pi_S)O_A V_1}_{\rm F}^2\le 2\eps/\lambda_r .
\]
Write $\Pi_S O_A V_1=\Phi(Z)C$. Applying $V_2^\top$ to the residual gives $A-V_2^\top\Phi(Z)C$, so
\begin{equation}\label{eq:necessary}
    \norm{A-V_2^\top\Phi(Z)C}_{\rm F}\le t,\qquad
    t=\sqrt{2\eps/\lambda_r},\quad u=\log(\rho/t)=k/4+O_g(\ell).
\end{equation}
Indeed $u=k/4+\tfrac12\log(\lambda_r/2)$ and $c_g/R\le\lambda_r\le1$, so $u\ge k/8$ eventually. We used only the span and did not need the separate readout coefficients to be integrable. The choices of $Z,C$ may depend arbitrarily on $A$.

\paragraph{Real lower bound.}
Pad to $m=\lfloor(1-16/\ell)r\rfloor$ for large $s$. The map $F(Z,C)=V_2^\top\Phi(Z)C$ is fixed before sampling $A$, has degree at most $d=D+1$ and uses $h=Pm+r\binom{m+D}{D}$ parameters. Even after projection to $n$ rows, the message list still has $P$ rows. Thus
\[
 \frac hL=\frac{Pm}{nr}+\frac{\binom{m+D}{D}}{n}
       =1-\frac{16}{\ell}+O_D(1/r+r/P+k^{-D}).
\]
Since $r$ grows faster than any fixed power of $\ell$, eventually $1/2\le h/L\le1-15/\ell$.

For comparison, Zhang and Kileel \cite[Corollary 2.20]{ZKtube} bound the log probability of lying within $t$ of this image by $-(L-h)u+L\log 2+O_D(h\log L)$. This already gives a lower bound $(1-C_D/\ell)r$ with a sufficiently large constant in the choice of $m$. To justify the particular constant $16$, we count grid cubes directly.

Any witness $F(Z,C)$ for \eqref{eq:necessary} lies in $[-\rho-t,\rho+t]^L$. In each coordinate translate a lattice of mesh $t$ to avoid any constant component of $F$. Use all its thresholds in the interval and the nearest one strictly beyond each end. Each coordinate-minus-threshold polynomial is nonzero as a polynomial. Their total number $M$ satisfies $h\le M\le L(2\rho/t+5)\le4L\rho/t$ eventually. By Warren's strict sign bound \cite{Warren,Alon}, they realize at most
\[
                      (4edM/h)^h\le(32ed\rho/t)^h
\]
strict patterns. Each such pattern between the outer thresholds specifies a single open cube. For a boundary witness, perturb the parameters toward points where all the polynomials are nonzero. These points are dense since the product polynomial is nonzero. The outer thresholds keep the perturbed images inside the grid. Passing to a constant-pattern subsequence puts the witness in the closure of a counted cube. We have imposed no bound on the parameters.

Enlarge the closures by $t$ in each coordinate to cover all successful targets. Each enlarged cube has volume $(3t)^L$. The sampling ball contains a cube of volume $(2\rho/\sqrt L)^L$. The log probability of success is at most
\[
 \begin{aligned}
 -(L-h)u+\tfrac12 L\log L+O_D(L)
 &\le -(15/8-1)\ell L+O_D(L)\\
 &\le -\ell L/2
 \end{aligned}
\]
eventually, since $\log L\le2\ell$. This proves the real exclusion.

\paragraph{Binary lower bound.}
Now pad to $m=\lfloor P^{1/D}/3\rfloor$. Each of at most $2^{Pm}$ lists gives one subspace of possible matrices $V_2^\top\Phi(Z)C$. The real coefficients vary freely. Since monomials reduce to square-free ones on the cube, the dimension $j$ of this space satisfies
\[
 \frac jL\le \frac{J_b}n=\frac1n\sum_{i=0}^D\binom mi
       =\frac{3^{-D}}{D!}+o(1)\le\frac1{18}+o(1).
\]
Compare the volume argument for quantized choices with free scales in \cite[Theorem 3.1]{SZZ}. For a fixed subspace, the fraction of the ball within distance $t$ is at most $2^{L/2}(t/\rho)^{L-j}$. Indeed, take the product of balls of radii $\rho,t$ along and perpendicular to the space for the numerator. For the denominator use the contained product with both radii $\rho/\sqrt2$.

Take the union over all lists. Since $Pm/(kL)\to1/3$ and $u/k\to1/4$, the log probability divided by $kL$ is at most
\[
                  \frac{\log 2}{3}-\frac{17}{72}+o(1).
\]
Since $\log 2<0.7$, the constant term is below $-1/360$. Thus the probability is at most $\exp(-kL/720)$ eventually. Here it is essential to use the leading term $k/4$ of $u$. The coarser estimate $u\ge k/8$ used for real messages would not suffice for the stated binary constant.

\paragraph{One event for both risks.}
Both exclusions concern the same draw. The exceptional probabilities sum to at most $e^{-\ell L/2}+e^{-kL/720}\le e^{-c\ell Pr}$ eventually, since $L\ge Pr/2$. Integer padding gives the strict lower bounds in \eqref{eq:tiny}. We used average risk for exclusion and uniform risk for construction.

For completeness, the clean widths are measurable in $O$. At fixed width, collect the monomials on the full list of $2P$ signed atoms in a matrix $\Psi$. For any list, orthogonally projecting the target vector of all answers onto $\operatorname{range}(\Psi)$ minimizes loss at each angle. This projection has the form $\Psi B w_\theta$ for some fixed matrix $B$, since the target is linear in $w_\theta$. Hence feasibility is equivalent to existence of a finite list and a matrix $B$ attaining the tolerance. Both risks are continuous in these variables and $O$, by compactness of the question space. Bounding all entries by an integer gives a compact feasible set with compact projection onto $O$. Taking the countable union proves measurability. This completes Theorem~\ref{th:prec}.

\section{Scope and open questions}\label{sec:end}
The kernel determines the affine approximation curve under average loss. For polynomial readout, rotating the questions can preserve that kernel while removing the advantage of localized count probabilities. At high precision the integer values of binary monomials impose a further cost.

For example, take a clean uniform count with $g=1$ and quadratic readout. The table gives orders up to constants, with $\ell=\log(2P)$ and fixed $0<\eps_0<1$. The second row holds with high probability for a Haar rotation. The fourth holds with high probability under \eqref{eq:chart}. In that row the real width divided by $s^{1/2}/\ell^2$ tends to one in probability. The optimal leading constant for bits remains open.
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
Questions & Mean squared tolerance & Real coordinates & Bits \\
\midrule
Original & $\eps_0$ & $s^{1/4}$ & $s^{1/4}$ \\
Typical rotation & $\eps_0$ & $s^{1/2}$ & $s^{1/2}$ \\
Original & $e^{-\ell^2}$ & $s^{1/4}\ell^{1/2}$ & $s^{1/4}\ell$ \\
Small rotation & $e^{-\ell^2}$ & $s^{1/2}/\ell^2$ & $s^{1/2}$ \\
Original & $0$ & $s^{1/2}$ & $s^{1/2}$ \\
\bottomrule
\end{tabular}
\end{center}
The last row uses the span bound and exact lookup. At any positive Gaussian fraction the exact real width is $P$. No finite binary message can achieve zero error, since even one fixed answer has a continuous law.

\paragraph{Open questions.} Which other query families admit the degree and width in Lemma~\ref{lem:cell}? Which orientations have intermediate costs? What is the binary width for noisy counts at moving tolerances? The real spectral criterion alone fails to determine this width even at zero noise.

The encoder knows the distribution and the family of future questions. We measure storage. Learning the maps from samples and evaluating them efficiently remain separate problems.

\phantomsection\pdfbookmark[1]{Research process and verification}{methods}
\section*{Research process and verification}\label{sec:methods}
\begingroup\small
\noindent\textbf{Origin.} Apollo Huang chose the research direction and requested successive reviews.

\smallskip\noindent\textbf{Mathematical development.} OpenAI Codex contributed to formulating the results, developing proofs, searching the literature, drafting the paper and writing Python checks. This included the spectral estimate, the binary construction and both rotation comparisons.

\smallskip\noindent\textbf{Automated review.} Codex with GPT-6 carried out the final adversarial review, including new derivations for Lemma~\ref{lem:norm} and Theorem~\ref{th:prec}. Earlier arguments were available to it.

\smallskip\noindent\textbf{Limits.} No independent human verification or formal proof checking is reported. The numerical tests check finite examples. The proofs use no empirical data.
\par\endgroup

\clearpage\pdfbookmark[1]{References}{references}

\par\vfill
\noindent{\footnotesize\color{tone}This paper is licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}.\par}
\end{document}